\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,textwidth=6.4in,textheight=9.12in,centering,headheight=15pt,headsep=17pt,footskip=28pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,xcolor}
\definecolor{ink}{RGB}{26,47,80}
\definecolor{teal}{RGB}{0,94,83}
\usepackage[unicode,bookmarksnumbered,colorlinks,linkcolor=ink,citecolor=teal,urlcolor=teal,
pdfauthor={Ruiqing Yan, Ting Gan},pdftitle={Two counterexamples to additivity of sandwiched Renyi coherent information}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\N}{\mathcal N}

\newcommand{\er}{\mathcal E}
\newcommand{\id}{\mathrm{id}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\ket}[1]{|#1\rangle}
\newcommand{\proj}[1]{|#1\rangle\langle #1|}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\Q}{Q_\alpha^{(1)}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\allowdisplaybreaks[2]
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}Two counterexamples to additivity of\\[.2em]
sandwiched R\'enyi coherent information\par}
\vspace{.6em}
{\large Ruiqing Yan \qquad Ting Gan\par}
 \vspace{.22em}
 {\small School of Computer Science, Wuhan University\par}
\end{center}
\begin{abstract}
At order $\alpha=30/29$, three uses of a qubit erasure channel
with erasure probability $5/8$ give strictly more optimized
sandwiched R\'enyi coherent information than three times the
one-use optimum. We certify the gap by rational inequalities.
A separate construction transfers the violation to a
self-complementary channel, which is degradable. For each channel we exhibit a rate
at which substituting the one-use optimum into the strong converse
exponent for entanglement generation gives a strict overestimate.
\end{abstract}

These examples answer both additivity questions in PC1~\cite{PC1}.
The erasure channel in the first example is antidegradable.
Whether additivity holds for degradable erasure channels remains
a separate question. The motivation comes from the regularized
entanglement-generation strong converse exponent~\cite[Theorem~5]{CT}.

\section{The counterexamples}
For a channel $\N:A\to B$ let $\omega_{RB}$ be the output when
the input state $\rho_A$ is purified on $RA$. Write
$\alpha>1$, $u=1-1/\alpha$ and $\beta=1/(1+u)$. In nats,
\begin{align}
 \Q(\N)&=\sup_{\rho_A}\inf_{\tau_B}
 \widetilde D_\alpha(\omega_{RB}\Vert I_R\otimes\tau_B),\label{eq:q}\\
 C_u(\N)&=\exp(u\Q(\N))=\sup_{\rho_A} f_u(\rho_A,\N),\nonumber\\
 f_u(\rho_A,\N)&=\inf_{\tau_B}
 \norm{(I_R\otimes\tau_B^{-u/2})\,\omega_{RB}
               (I_R\otimes\tau_B^{-u/2})}_{\alpha} .\label{eq:f}
\end{align}
Here $\widetilde D_\alpha$ is the sandwiched divergence, the norm
is Schatten, $\tau_B$ is a density operator and $I_R$ is unnormalized.
We use natural logs. Changing to bits preserves every additivity
comparison. All dimensions are finite. Inverse powers use the
usual support convention, or limits from positive definite states.

\begin{theorem}
Let $\er$ be the qubit erasure channel with survival probability
$p=3/8$ and erasure probability $q=5/8$. At $\alpha=30/29$,
\begin{equation}\label{eq:cert}
 C_u(\er)^3 < 1.0000000009027
 < 1.0000000009034 < C_u(\er^{\otimes3}).
\end{equation}
There also exists a finite-dimensional channel $\mathcal L$ equal
to its complement, hence degradable, with
$C_u(\mathcal L^{\otimes3})>C_u(\mathcal L)^3$ at the same order.
\end{theorem}

\noindent
The three-qubit input puts almost all its weight on the vacuum
$\ket{000}$. On the span of $\ket{100},\ket{010},\ket{001}$,
give equal weight to the two directions orthogonal to the uniform
superposition. Explicitly, with $\mathbf j=(1,1,1)^\top$, use
\[
 \rho_x=(1-3x)\proj{000}+xK,\qquad
 K=\tfrac32(I_3-\mathbf j\mathbf j^\dagger/3),\qquad x=3/10^8.
\]
The small coherence within this subspace matters because retaining
two of the three sites gives nonzero eigenvalues $3/2,1/2$ in the
compression of $K$. The proof uses only these small spectra.

\section{Scalar reductions}
In a joint isometric realization write $E$ for the environment
and $\rho_{BE}$ for the output including it. Apply the operator
$\tau_B^{-u/2}$ to the pure output on $RBE$. The resulting
marginals on $RB$ and on $E$ have the same nonzero spectra. Hence
\begin{equation}\label{eq:environment}
 f_u(\rho_A,\N)=\inf_{\tau_B}
 \norm{\tr_B[(\tau_B^{-u}\otimes I_E)\rho_{BE}]}_\alpha.
\end{equation}
For a classical output flag with probabilities $\pi_j$, the value
of \eqref{eq:f} is the weighted sum of the branch values. Indeed
data processing \cite{FL} allows pinching the conditioning state
in the flags. If that state assigns weights $a_j$, the minimized
$\alpha$-th power for fixed weights is
$\sum_j\pi_j^\alpha a_j^{1-\alpha} f_j^\alpha$.
Choose $a_j$ proportional to $\pi_j f_j$. In particular for
$m$ erasures we average \eqref{eq:environment} over independent
survival masks $S$, with $B$ the positions in $S$ and $E$ the rest.

\subsection{The optimized one-use value}
Use
$\norm{Y}_\beta=(\tr Y^\beta)^{1/\beta}$ for $Y\ge0$.
For a survival the minimum is
$\inf_\tau\tr\tau^{-u}\rho=\norm\rho_\beta$ by pinching in the
eigenbasis of $\rho$ and scalar minimization. For an erasure
the value is $\norm\rho_\alpha$. Thus
\begin{equation}\label{eq:single}
 C_u(\er)=\max_{\lambda\in\Delta_2}
 \left\{p\norm\lambda_\beta+q\norm\lambda_\alpha\right\},
\end{equation}
where $\Delta_2$ is the probability simplex.
\subsection{The three-use value}
For a mask $S$ of surviving positions write $T=S^c$ and let
$K_S,K_T$ be the respective principal submatrices.
For each mask the minimization in \eqref{eq:environment}
reduces to
\begin{equation}\label{eq:mask}
 f_S^\alpha=\inf_{0<a<1}\left\{
 [(1-3x)a^{-u}+x(1-a)^{-u}\norm{K_S}_\beta]^\alpha
 +x^\alpha a^{-u\alpha}\tr K_T^\alpha\right\}.
\end{equation}
Indeed the objective before raising to $\alpha$ is convex in the
conditioning state by operator convexity of the inverse power,
monotonicity of the norm on positive matrices, and the triangle
inequality.
First pinch off the unused subspace by averaging over phases on it.
A phase on the excitations of $S$ is equivalent to
the inverse phase on $T$, since $\rho_x$ commutes with the total
number. Phase averaging makes the conditioning state block diagonal
between vacuum and the one-excitation space. Mass outside the support
cannot help. With vacuum probability $a$ the cross terms between
$S$ and $T$ disappear in the partial trace. Minimizing within the
excitation block gives \eqref{eq:mask}.

The nonzero spectra for $|S|=0,1,2,3$ are respectively empty,
$(1)$, $(3/2,1/2)$ and $(3/2,3/2)$.

\section{The finite check}
We now set $u=1/30$, $\beta=30/31$, $\alpha=30/29$. The
decimals in \eqref{eq:cert} are exact rationals.
\paragraph{The unique optimum.}
Let $z\in[0,1]$ be the ratio of smaller to larger eigenvalue.
The objective in \eqref{eq:single} is
\[
 B(z)=\frac{p(1+z^\beta)^{1/\beta}+q(1+z^\alpha)^{1/\alpha}}{1+z}.
\]
For $0<z<1$ its derivative has the sign of $J(z)-q/p$, where
\[
 J(z)=\frac{z^{-1/31}-1}{1-z^{1/29}}
        [(1+z^\beta)(1+z^\alpha)]^{1/30}.
\]
It is useful to check strict monotonicity without any numerical
optimization. Put $z=e^{-h}$, $k=30$, $a=h/[2(k+1)]$ and
$b=h/[2(k-1)]$. Then
\[
 J(e^{-h})=\frac{\sinh a}{\sinh b}
          [4\cosh(ka)\cosh(kb)]^{1/k}.
\]
The logarithmic derivative times $h$ is
$a\coth a-b\coth b+a\tanh(ka)+b\tanh(kb)>0$,
since $a\coth a>1$ and $b\coth b-1<b\tanh b$.
For $z_- =28830503/10^{15}$ and $z_+=28830504/10^{15}$,
\[
 J(z_-)>5/3+3/10^{10},\qquad J(z_+)<5/3-15/10^{10}.
\]
The global maximum therefore lies in this bracket. Bound the
numerator of $B$ at $z_+$ and the denominator at $z_-$ and cube
the resulting upper bound. This gives the first inequality of
\eqref{eq:cert}.

\paragraph{Three uses.}
Write $(T_0(t),T_1(t),T_2(t),T_3(t))=
(0,1,(3/2)^t+(1/2)^t,2(3/2)^t)$.
For a mask of size $j$, bound $a^{-u\alpha}\ge1$ in the second
term of \eqref{eq:mask} and minimize the first. The following
lower bound gives the last inequality of \eqref{eq:cert}:
\[
 \sum_{j=0}^3\binom3j p^jq^{3-j}
 \left(\big[(1-3x)^\beta+x^\beta T_j(\beta)\big]^{\alpha/\beta}
                 +x^\alpha T_{3-j}(\alpha)\right)^{1/\alpha}.
\]

\paragraph{Checking the inequalities.}
All powers have positive rational exponents. At each power
$(c/d)^{a/b}$ use the two grid points $j/H,(j+1)/H$ with
$H=10^{32}$ determined by
$j^b d^a\le c^a H^b<(j+1)^b d^a$. Use upper or lower endpoints
according to monotonicity, keeping all other operations rational.
The accompanying \texttt{check.py} implements exactly these
comparisons using the Python standard library. The strict gap in
\eqref{eq:cert} exceeds $7/10^{13}$ in the exponentiated quantities.

\section{A degradable counterexample}
Let $V:A\to BE$ be any channel isometry for $\N$. Give the sender
an additional register $X$ of dimension $D$. Form the channel
$\mathcal L_D(\N)$ with two equally likely branches,
\[
 \begin{array}{c|cc}
 &\text{receiver}&\text{environment}\\ \hline
 +& BX&E\\
 -& E&BX .
 \end{array}
\]
Both sides learn the branch. Concretely, take the coherent
superposition of $V\otimes I_X$ and its output swap, with amplitudes $1/\sqrt 2$, placing the
two alternatives in the orthogonal summands of
$(BX\oplus E)^{\otimes2}$ in the displayed order. The isometry is
invariant under exchange of the two outputs. Thus the channel equals
its complement and is degradable.

\begin{lemma}\label{lem:id}
For every $\N$ one has
$C_u(\N\otimes\id_D)=D^u C_u(\N)$.
\end{lemma}
\begin{proof}
For an arbitrary joint input take the conditioning state
$\tau_B\otimes I_X/D$ in \eqref{eq:environment}. The environment
operator is $D^u$ times the one obtained from the marginal input on
$A$. Conversely take a product input with $X$ maximally mixed.
Averaging the conditioning state over unitaries on $X$ cannot
increase the objective by convexity as in \eqref{eq:mask}. The
average has precisely the restricted form just used.
\end{proof}

\begin{proposition}\label{prop:lift}
Write $e=\dim E$, $\mathcal L=\mathcal L_D(\N)$.
For every $m\ge1$,
\[
 C_u(\mathcal L^{\otimes m})\ge (D^u/2)^m C_u(\N^{\otimes m}),
 \qquad
 C_u(\mathcal L)\le\tfrac12[D^u C_u(\N)+e^u].
\]
Any strict $m$-use superadditivity at a fixed $\alpha>1$ therefore
gives the same strict inequality for a self-complementary channel
at that order. In particular \eqref{eq:cert} gives an explicit
example with $D=10^{420}$.
\end{proposition}
\begin{proof}
Use a product of the optimizing $m$-site input and maximally mixed
ancillas. The branch labels are jointly available as classical
flags, since orthogonal summands at the environment remove all
cross terms. Keep just the all-plus pattern and apply Lemma~\ref{lem:id}.
For the upper bound the plus branch costs at most $D^u C_u(\N)$.
In the minus branch use $I_E/e$ as the conditioning state. The
remaining density matrix has Schatten $\alpha$-norm at most one.
In the explicit example $e=3$ and $e^u/D^u<2\cdot10^{-14}$.
In fact the ratio of the three-use lower bound to $(D^u/2)^3$
is greater than $(C_u(\er)+2/10^{14})^3$ by the same rational
comparisons in \texttt{check.py}. Taking $\N=\er$ completes
the proof of Theorem~1.
\end{proof}

\section{A strict gap in the generation exponent}
For $0<u<1$ set $\alpha=1/(1-u)$, $\beta=1/(1+u)$ and
$Q_\alpha(\N)=\lim_{n\to\infty}\Q(\N^{\otimes n})/n$.
In nats, the unassisted entanglement-generation strong converse
exponent and its one-use replacement are, respectively,
\[
 E_{\rm gen}(R)=\sup_{0<u<1} u[R-Q_\alpha(\N)],\qquad
 E_{\rm one}(R)=\sup_{0<u<1}\{uR-\log C_u(\N)\}.
\]
The operational interpretation of the first formula follows
from~\cite[Theorem~5]{CT}. We consider generation only.

Let $B_3(u)$ denote the displayed three-use lower bound in
Section~3 with $x,p$ fixed. Its derivation from~\eqref{eq:mask}
holds for all $0<u<1$. Put $h(u)=\frac13\log B_3(u)$.
To see that $h$ is convex, use the convex perspective
\[
 (r,y)\longmapsto r\log\sum_i\exp(y_i/r),\qquad r>0,
\]
which is increasing in each $y_i$. For each mask, apply it first
with $r=1+u$ to the logarithms of $1-3x$ and the positive
eigenvalues of $xK_S$. Use the result as one coordinate alongside
the logarithms of the positive eigenvalues of $xK_T$, now with
$r=1-u$. Finally add the log mask probabilities and apply the same
map with $r=1$ across masks. This gives $\log B_3(u)$.

Take $g=h$ for $\N=\er$ and $g=h+u\log D-\log 2$ for
$\N=\mathcal L_D(\er)$ with $D=10^{420}$. By repeating the
three-use input, using additivity of the sandwiched conditional
entropy on product states~\cite[Eq.~(7)]{CT} and
Proposition~\ref{prop:lift}, we have $uQ_\alpha(\N)\ge g(u)$.
At $u_0=1/30$ the certificates above give
$g(u_0)>\log C_{u_0}(\N)$. Since $B_3(0)=1$ by continuity and
$C_{u_0}(\N)\ge1$ by a pure input, $R=g'(u_0)>0$.
The supporting line at $u_0$ gives
\[
 E_{\rm gen}(R)\le u_0R-g(u_0)
 < u_0R-\log C_{u_0}(\N)\le E_{\rm one}(R).
\]

\paragraph{AI assistance.}
AI systems generated the initial mathematical draft and assisted
with proof checks and revision. The claims await independent
human review.
The integer certificate checks only the specified scalar inequalities.

\end{document}